\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\newcommand{\rank}{\operatorname{rank}}
\allowdisplaybreaks[1]
\date{}
\title[Finite product lattices and prime constellations]{Finite product lattices of shifted integers\\ and prime constellations}
\hypersetup{pdftitle={Finite product lattices of shifted integers and prime constellations},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the eighteenth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\pr}{\mathbb P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cC}{\mathcal C}
\begin{document}
\begin{abstract}
We determine the integer lattice generated by the prime valuation
vectors of $(j,j+2,j+6,j+8)$ relative to a fixed row, for $2\le j\le Y$.
For every nonempty subset of these shifts we compute the free
rank and torsion of the obstruction group for every $Y\ge3$. We
give the exact thresholds for rational and integral spanning, and
nested integral bases from the latter threshold onwards. For all
four shifts the only constraints from $Y=64$ onwards equate prime
coordinates supported on the same single row. Rational spanning
begins at $56$. From $56$ to $63$ the remaining obstruction is
cyclic of order $24$, witnessed by an explicit tuple of rationals. For the first two shifts the description holds from $Y=12$,
and the rank lost by coupling the two coordinates counts the twin
primes with smaller member in $(Y/2,Y]$. We also classify the cokernel
for the two shifts on $K\le j\le N$ when $K\ge300$ and $5N\ge12K-21$.
A graph on prime coordinates gives a free basis. Besides twin pairs,
two families of prime triples occur, and a nine-prime component can
occur at equality. Both orientations of this last component occur.
\end{abstract}
\maketitle

\section{Finite simultaneous products}
For a finite nonempty set $H$ of nonnegative shifts, let
$U_j=(j+h)_{h\in H}$. We study products
\begin{equation}\label{prod}
     \prod_{j=K}^N U_j^{\,a_j},\qquad
     a_j\in\Z,\qquad \sum_{j=K}^N a_j=0 ,
\end{equation}
where $2\le K<N$. Multiplication is componentwise. Each shift uses the
same exponents, and the numerator and denominator have the same number
of factors, counted with multiplicity.

Elliott \cite{Ell} proved a simultaneous product theorem for pairs of
values $P(n),P(n+t)$ of certain rational functions, including $P(n)=n$.
Elliott and Kish \cite{EK} give a harmonic analysis of related product
groups, including a simultaneous representation problem. In these
problems the indices can run arbitrarily far. The same freedom is used
in the affine representation theorem of the eleventh paper in this
series \cite{Hao}. A prescribed upper bound
leaves arithmetic obstructions even for $(j,j+2)$. We determine them
for every prefix in the families above and for a range of intervals with
a moving lower endpoint. Our proofs use integer elimination and
connected components. The prime counts below are exact identities.
The argument leaves the frequency of twin primes open. Computing
valuations already involves factorization, and we claim no advantage
over sieving.

Write $\pr$ for the primes. Separate the copies of each prime in
different coordinates by putting
\[
 \Lambda_H(N)=\bigoplus_{h\in H}\ \bigoplus_{\substack{p\in\pr\\p\le N+h}}
            \Z e_{h,p},\qquad
 A_j=\sum_{h,p}v_p(j+h)e_{h,p}.
\]
The image of \eqref{prod} under valuations is
$\Gamma_H[K,N]=\langle A_j-A_K:K<j\le N\rangle_{\Z}$.
Put $R_H(N)=\rank\Gamma_H[2,N]$. For $2\le j\le N$ let
\[
 S_j(H,N)=\{h\in H:j+h\in\pr,\ 2j+h>N\}.
\]
For each $h\in S_j$ the coordinate $(h,j+h)$ occurs only in row $j$,
with valuation one. Define $\cL_H(N)\subseteq\Lambda_H(N)$ by the
equalities
\begin{equation}\label{only}
 x_{h,j+h}=x_{h',j+h'}\qquad(h,h'\in S_j(H,N),\ 2\le j\le N).
\end{equation}
The groups of coordinates in \eqref{only} are disjoint, so
$\Lambda_H(N)/\cL_H(N)$ is free of rank $\sum_j (|S_j|-1)_+$.

\begin{theorem}\label{prefix}
Let $\varnothing\ne H\subseteq\{0,2,6,8\}$ and $N\ge64$, or let
$\varnothing\ne H\subseteq\{0,2\}$ and $N\ge12$. Then
\[
  \Gamma_H[2,N]=\cL_H(N),\qquad
  R_H(N)=\sum_{h\in H}\pi(N+h)-\sum_{j=2}^N(|S_j|-1)_+ .
\]
Dropping the condition $\sum a_j=0$ gives the same lattice.
For the full four shifts, $\cL_H(N)/\Gamma_H[2,N]\simeq\Z/24\Z$
for $56\le N\le63$. For the pair $\{0,2\}$ equality fails at $N=11$.
\end{theorem}

\begin{corollary}\label{counts}
Under the hypotheses of Theorem~\ref{prefix}, for $|H|\ge2$,
\begin{equation}\label{ie}
 \sum_{\varnothing\ne J\subseteq H}(-1)^{|J|+1}R_J(N)
 =\#\{2\le j\le N:2j+\min H>N,\ j+H\subseteq\pr\}.
\end{equation}
In particular, with $\pi_2(x)=\#\{p\le x:p,p+2\in\pr\}$,
\[
 R_{\{0\}}(N)+R_{\{2\}}(N)-R_{\{0,2\}}(N)
   =\pi_2(N)-\pi_2(\lfloor N/2\rfloor).
\]
The ranks can be computed by reducing the integer valuation
matrices over any prime field.
\end{corollary}

\begin{proof}
For fixed $j$ the contribution to the rank deficiency for $J$ is
$|S_j(H,N)\cap J|-\ind_{S_j(H,N)\cap J\ne\varnothing}$.
The linear terms vanish in the alternating sum. The sum of the
indicators with the signs in \eqref{ie} is one precisely for $S_j=H$,
and is zero otherwise. Freeness of the cokernel gives the rank
assertion in every characteristic by the Smith normal form.
\end{proof}

For example, at $N=103$ the two single ranks are both $27$ and the
paired rank is $51$. The three smaller primes are $59,71,101$.
For the four shifts, the rank sums over subsets of sizes $1,2,3,4$
are $112,304,281,88$. Their alternating sum is one, corresponding to
$101,103,107,109$.

Theorem~\ref{interval} below gives the interval analogue for the pair.
Corollary~\ref{triples} recovers two distinct prime triples by deleting
a single row. Theorem~\ref{sharp} gives all fifteen prefix thresholds.
Corollary~\ref{power} exhibits a tuple whose least representable
positive power drops from $24$ to $1$ in one step.

\section{Adding one row}
Let
\[
 W_j=(1,A_j),\qquad
 \cC_H(N)=\frac{\Z\oplus\cL_H(N)}{\langle W_2,\ldots,W_N\rangle}.
\]
Subtracting multiples of $W_2$ identifies $\cC_H(N)$ with
$\cL_H(N)/\Gamma_H[2,N]$. The added coordinate keeps track of length.

\begin{lemma}\label{jump}
Suppose all shifts are even and $N\ge6$. For odd $N$ let $\Delta$ be
one if some $N+h$ is prime, and zero otherwise. For $N=2k$ let
$\Delta$ count the shifts $h$ for which
\begin{equation}\label{split}
 j=k-h/2\ge2,\qquad j+h\in\pr,\qquad
 j+h'\in\pr\text{ for some }h'\in H,\ h'>h .
\end{equation}
If $\Delta>0$, then $\cC_H(N)\simeq\cC_H(N-1)\oplus\Z^{\Delta-1}$.
If $\Delta=0$, then $\cC_H(N)$ is a quotient of $\cC_H(N-1)$ by
one element.
\end{lemma}
\begin{proof}
Extend old vectors by zero. At odd $N$ no old equality is released,
since $2j+h$ is even. All new prime coordinates belong to row $N$
and are equal there. At even $N$ there are no new primes. A coordinate
can leave its group in \eqref{only} only at $2j+h=N$. A free direction
appears precisely when another member of that group remains, as in
\eqref{split}. Distinct releases belong to distinct groups.

Thus the quotient of the new allowed lattice by the old one is
$\Z^\Delta$. At an odd step read any new prime coordinate. At an even
step read the released coordinate minus one retained coordinate in
each affected group. These maps are onto, with the old lattice as kernel.
In these coordinates $W_N$ maps to $(1,\ldots,1)$, since a released
prime occurs as twice itself while its retained companion does not
occur. If $\Delta>0$, this vector extends to an integral basis.
Lift the first basis element by $W_N$ and the rest arbitrarily.
Factoring out all rows gives the stated splitting. When $\Delta=0$
the ambient lattice is unchanged.
\end{proof}

\subsection{Exact thresholds and the smaller prefixes}

Write $a_H(N)=1+\rank\cL_H(N)$ and $D_H(N)=\Z\oplus\cL_H(N)$.
The two thresholds refer to spanning $D_H(N)$ by
$W_2,\ldots,W_N$ over $\Q$ and over $\Z$, respectively.

\begin{theorem}\label{sharp}
For each nonempty $H\subseteq\{0,2,6,8\}$, the rational rank formula
in Theorem~\ref{prefix} holds exactly for $N\ge T_{\Q}$, and
$\Gamma_H[2,N]=\cL_H(N)$ exactly for $N\ge T_{\Z}$.
The thresholds are as follows. The column $d$ specifies a column
$W_d$ to omit at $T_{\Z}$, with a dash for no omission.
\begin{center}
\begin{tabular}{@{}crrr@{\qquad\quad}crrr@{}}
\toprule
$H$ & $T_{\Q}$ & $T_{\Z}$ & $d$ & $H$ & $T_{\Q}$ & $T_{\Z}$ & $d$\\
\midrule
$\{0\}$ &4&4&-- & $\{2,8\}$ &14&14&--\\
$\{2\}$ &6&6&-- & $\{6,8\}$ &19&19&--\\
$\{6\}$ &8&8&-- & $\{0,2,6\}$ &30&32&3\\
$\{8\}$ &8&8&-- & $\{0,2,8\}$ &28&28&--\\
$\{0,2\}$ &12&12&-- & $\{0,6,8\}$ &32&36&11\\
$\{0,6\}$ &12&12&-- & $\{2,6,8\}$ &34&34&--\\
$\{0,8\}$ &18&18&3 & $\{0,2,6,8\}$ &56&64&9\\
$\{2,6\}$ &16&16&-- & & & &\\
\bottomrule
\end{tabular}
\end{center}
At $N=T_{\Z}$ the remaining columns form an integral basis.
For larger $N$ retain this basis and append $W_N$ at each step
with $\Delta=1$. Subtracting $W_2$ from the other basis columns
and dropping the length coordinate gives a basis of $\Gamma_H[2,N]$.

For $3\le N<T_{\Z}$ the free rank of $\cC_H(N)$ is
\[
 a_H(N)-(N-1)+\ind_{\{H=\{0,8\},\,N\in\{16,17\}\}} .
\]
Its torsion subgroup is cyclic and trivial except in the following cases:
\[
\begin{array}{c|c|r}
 H & N & \text{order}\\ \hline
 \{0,2,6\} &30,31&2\\
 \{0,6,8\} &30,31&2\\
 \{0,6,8\} &32,\ldots,35&8\\
 \{0,2,6,8\} &56,\ldots,63&24
\end{array}
\]
\end{theorem}

\begin{proof}
We give the computation and explain why a single basis at the terminal
index $T=T_{\Z}$ determines every earlier prefix. Use columns $W_j$
in order and retain one coordinate from each group in \eqref{only}.
Start with a row of ones. For each $h$ in increasing order and each
prime $p\le T+h$, put $i=p-h$. If $i\ge2$ and $2p-h>T$, skip this
coordinate if $i$ was marked previously, and otherwise mark $i$.
For each retained coordinate append the row
$(\sum_{\nu\ge1}\ind_{p^\nu\mid j+h})_{2\le j\le T}$.
These are integral coordinates on $D_H(T)$.

The square matrix after the indicated omission has absolute determinant
one in each of the fifteen cases. In the four cases with an omission,
solve $W_d=\sum_{j\ne d}c_jW_j$ and put $c_d=-1$.
The final coefficients, starting at index $j_0$, are
\[
\begin{array}{c|r|l}
 H& j_0 & (c_{j_0},\ldots,c_T)\\ \hline
 \{0,8\} &16&(-1,0,0)\\
 \{0,2,6\} &30&(7,0,2)\\
 \{0,6,8\} &30&(1,0,2,0,0,0,-8)\\
 \{0,2,6,8\} &56&(-31,0,0,0,0,0,0,0,-24)
\end{array}
\]
These certificates use only rational elimination. In particular the
last basis omits $W_9$, while the maximal minors obtained by omitting
$W_{56}$ and $W_{64}$ have absolute values $31$ and $24$.

Embed $D_H(N)$ into $D_H(T)$ by extending the prime coordinates by
zero. The equalities at $T$ among old coordinates were already
present at $N$, and any new coordinate in a group belongs to a
row beyond $N$. The embedding is primitive because coordinate equalities and zeros
define it in the full ambient group. Hence
$D_H(T)/D_H(N)$ is free. Modulo the first $N-1$ columns, replacing
$D_H(N)$ by $D_H(T)$ adds only a free summand of rank $a_H(T)-a_H(N)$.

Without an omission, or before the omitted column enters, the
prefix is part of a basis. Otherwise quotient first by the basis
columns through $N$. The sole remaining relation is the vector
$(c_{N+1},\ldots,c_T)$ in the surviving coordinates. Its gcd gives
the torsion order when the vector is nonzero. When it vanishes the
rank of the prefix drops by one from the number of columns.
The displayed tails suffice, since each has gcd one. This proves
both the free rank and the torsion list for every earlier prefix.

For persistence, $\Delta\le1$ at every step $N\ge6$ for the full
set of shifts, hence also for any subset. Indeed let $N=2k$.
For odd $k$ only $h=0$ can release a coordinate, since $8$ is last.
For even $k$ simultaneous releases at $2,6$ would require
$k+1,k+3,k+5$ all prime, precluded by divisibility by three.
At odd steps the bound is automatic. The step from $4$ to $5$ for
$H=\{0\}$ simply adds the coordinate for $5$.
Lemma~\ref{jump} now propagates both rational and integral spanning
once attained. In the integral case it gives the asserted nested
bases, since the new column maps to a generator whenever $\Delta=1$.
Direct counting also gives $a_H(3)>2$ for all $H$ and
$a_H(4)>3$ except for $H=\{0\}$. For minimality, at $N=T_{\Q}-1$ one has $a_H(N)>N-1$ by direct
counting in every case except $H=\{0,8\}$, whose rank loss at $17$ was
just computed. For $T_{\Q}\le N<T_{\Z}$ the free rank formula
gives zero and the torsion is nontrivial. This proves the thresholds.
\end{proof}

For example, the four-shift rank over a prime field is one less
than the rational rank for $56\le N\le63$ in characteristics $2$
and $3$, and agrees with it in every other characteristic. Indeed,
$\cL_H(N)$ is a direct summand of $\Lambda_H(N)$, and the single
nonunit invariant factor is $24$.

\begin{proof}[Proof of Theorem~\ref{prefix}]
Apply Theorem~\ref{sharp}. Dropping the length condition does not
enlarge the lattice in the stated ranges, because every $A_j$ already
satisfies \eqref{only}.
\end{proof}

\begin{corollary}\label{power}
For $H=\{0,2,6,8\}$ consider the vector
\[
 V=U_{64}/U_2=(32,33/2,35/4,36/5).
\]
For $56\le N\le63$ its valuations satisfy \eqref{only}. For every
$N\ge3$ the powers representable on $[2,N]$ are given by
\[
 \{k\in\Z:V^k\text{ has a representation \eqref{prod}}\}=
 \begin{cases}
 \{0\}, &N\le55,\\
 24\Z, &56\le N\le63,\\
 \Z, &N\ge64.
 \end{cases}
\]
\end{corollary}
\begin{proof}
For $N\ge64$ the defining quotient suffices. For $56\le N\le63$
the coordinates in \eqref{only} vanish since the primes in $V$ are
at most $11$. For $N\le63$ a representation of $V^k$ gives an integral
relation among $W_2,\ldots,W_{64}$ with coefficient $k$ at $W_{64}$.
The relation in the proof of Theorem~\ref{sharp} generates all
relations since the other columns after omitting $W_9$ form a basis
and $c_9=-1$. Its last coefficient is $-24$, and its coefficients
at indices $57$ through $63$ vanish. As $c_{56}=-31$, a nonzero multiple must use index $56$.
Conversely $c_2=33$ gives the identity
\[
 V^{24}=U_2^9\prod_{j=3}^{56}U_j^{c_j}.
\]
The exponents on the right sum to zero. They are listed in
\texttt{anc/check\_prefix.txt}.
\end{proof}

\begin{proposition}\label{other}
For $H=\{0,4,6,10\}$ put $d(N)=\rank\cC_H(N)$. For every $k\ge5$,
\[
 \big(d(2k)-d(2k-1)\big)_+
   =\ind_{\{k,k+2,k+6,k+8\}\subseteq\pr}.
\]
\end{proposition}
\begin{proof}
For even $k$, only $h=6$ can release a coordinate. For odd $k$ the
only possibilities are $0,4$. A double release requires $k,k+2$
prime. Then $k+4,k+10$ are multiples of three, so the companions
required by \eqref{split} are exactly $k+6$ and $k+8$, respectively.
Apply Lemma~\ref{jump}.
\end{proof}

\section{An interval and its graph}
For the rest of the paper fix $H=\{0,2\}$. Write $R[K,N]$ for
$\rank\Gamma_H[K,N]$, and use $+$ for the left coordinate and $-$
for the right coordinate. For $\sigma\in\{+1,-1\}$ set
\[
 K_\sigma=K+1-\sigma,\qquad N_\sigma=N+1-\sigma .
\]
The integer on side $\sigma$ in row $j$ is $j+1-\sigma$. Put
\[
 M=\lfloor N/2\rfloor,\qquad B=M-K,\qquad b=\lfloor\sqrt K\rfloor.
\]

\begin{theorem}\label{graph}
Suppose $K\ge300$ and $B\ge3b+4$. Use vertices $(\sigma,p)$
for $B<p\le N_\sigma$, $p\in\pr$, and one extra vertex $0$.
For each $K\le j\le N$, join the prime above $B$ dividing $j$ on
the left to the prime above $B$ dividing $j+2$ on the right. Replace
a missing endpoint by $0$. The nonzero components, meaning the
components disjoint from $0$, index a free basis of
$\Lambda_H(N)/\Gamma_H[K,N]$. In particular $x$ belongs to
$\Gamma_H[K,N]$ precisely when for each such component $C$,
\begin{equation}\label{balance}
    \sum_{(+,p)\in C}x_{+,p}=\sum_{(-,p)\in C}x_{-,p}.
\end{equation}
The individual $A_j$, $K\le j\le N$, belong to $\Gamma_H[K,N]$.
\end{theorem}

\begin{proof}
In the quotient by row differences send each prime to the image of
its basis vector on the corresponding side, and extend by complete
additivity to functions $f,g$, respectively. All additions take
place in an abelian group. With $h_0$ the common image of the rows
and $c=f(2)+g(2)$, we have
\begin{align}
  f(n)+g(n+2)&=h_0 &&(K\le n\le N),\label{rows}\\
  f(n)+g(n+1)&=h_0-c &&(\lceil K/2\rceil\le n\le M).\label{even}
\end{align}
The second relation follows from even indices. Comparison gives
arithmetic progressions of differences $-c$ on $[K,M]$ for $f$
and $c$ on $[K+1,M+2]$ for $g$.

Put $I=[K+1,M]$ and $\ell=\lfloor K/b\rfloor+1\le b+3$.
The four products $b\ell,(b+1)\ell,b(\ell+1),(b+1)(\ell+1)$
belong to $I$, since the largest is at most $K+3b+4$. Their
alternating sum is one, whereas the alternating sum of their
$f$-values is zero by additivity. Hence $c=0$.

For $b\le i<2b$, both $i\ell_i$ and $(i+1)\ell_i$ belong to $I$,
where $\ell_i=\lfloor K/i\rfloor+1$, since the latter product is at
most $K+i+b+3$. It follows that each function is constant on
$[b,2b]$. Comparing $b$ with $2b$ gives $f(2)=g(2)=0$. By doubling
each smaller integer until it enters $[b,2b]$, we find that each
function takes its value at one, hence zero, throughout $[1,2b]$.
The value at $b\ell$ is zero as well. This gives zero on both
progressions and $h_0=0$. Finally, for $2b<i\le B$ we have
$i\ell_i\in I$ and $\ell_i\le2b$. In summary,
\begin{equation}\label{small}
 f([K,M])=g([K+1,M+2])=f([1,B])=g([1,B])=\{0\}.
\end{equation}

Since $N+2\le 2K+2B+3<B^2$ by the bound on $B$ and $K<(b+1)^2$,
each integer in a row has at most one prime factor above $B$,
counted with multiplicity. We may add the relations just proved to
the presentation of the quotient. These kill the small prime
generators and replace row differences by the rows themselves.
Conversely these relations imply all row differences. After changing
the sign of the right generators, each remaining row simply
identifies the generators at its endpoints, with $0$ representing
zero. Taking one generator per nonzero component gives an inverse to
the coordinate map \eqref{balance}.
\end{proof}

\section{Classification of components}
\begin{theorem}\label{interval}
Suppose $K\ge300$ and $5N\ge12K-21$. The following list gives all
nonzero components in Theorem~\ref{graph}. Each admissible choice of
parameters gives one component. Every number displayed as a vertex
must be prime.
\begin{enumerate}
\item[\textup{I.}] For $N/2<p\le N$ the vertices are $p$ on the
left and $p+2$ on the right.
\item[\textup{II.}] For either sign $\sigma$ and
\begin{equation}\label{paircond}
 2r\le K-(1+\sigma)/2,\qquad 5r>N_\sigma ,
\end{equation}
the vertices are $r$ on side $\sigma$ and $2r+\sigma,3r+2\sigma$
on the other side.
\item[\textup{III.}] Only when $5N=12K-21$, take
\begin{equation}\label{exception}
 r\equiv-\sigma\pmod{12},\quad
 K=\frac{10r+(5\sigma+3)/2}{3},\qquad N=8r+2\sigma-3.
\end{equation}
The vertices on side $\sigma$ and the opposite side are respectively
\begin{align*}
 &r,\quad u=\frac{10r+\sigma}{3},\quad w=\frac{9r-\sigma}{2},
             \quad v=\frac{15r+\sigma}{2},\quad a=6r+\sigma,\\
 &p=2r+\sigma,\quad q=\frac{5r+2\sigma}{3},\quad
               t=\frac{3r+\sigma}{2},\quad d=7r+2\sigma .
\end{align*}
There is at most one such component.
\end{enumerate}
\end{theorem}

\begin{proof}
Here $M\ge6K/5-13/5$, so $B\ge3b+4$. All listed vertices exceed
$B$ (for II use $N<5K/2$ and $r>N/5$). We first verify that each
list gives a whole component. Type I has a single edge. In II the
only multiples of $r$ in $[K_\sigma,N_\sigma]$ are $3r,4r$.
They meet $3r+2\sigma$ and $2(2r+\sigma)$, respectively. The other
side contains no further multiples of either prime by \eqref{paircond}
and $6r-4>N+2$.

For III substitute \eqref{exception} into the bounds on the multiplier
of each vertex $z$ on side $\tau$, namely
$\lceil K_\tau/z\rceil$ and $\lfloor N_\tau/z\rfloor$.
In the order displayed above, the lists of multipliers are
$[4,7],\{2\},\{1\},\{1\},\{1\}$ and
$[2,3],\{3,4\},[3,5],\{1\}$. The eight edges are therefore
\begin{equation}\label{edges}
\begin{array}{c|cccccccc}
 \sigma &4r&5r&6r&7r&a&2u&w&v\\
 -\sigma&2p&3q&4t&d&3p&4q&3t&5t
\end{array}
\end{equation}
with the integer in the second row exceeding the first by $2\sigma$.
The graph is connected. The two signs would require values of $r$
differing by $1/2$, proving uniqueness.

\smallskip
\noindent\emph{Reduction to the least prime.}
Fix a nonzero component. Use the homomorphism \eqref{balance} to
$\Z$ for this component, writing $F_+=f,F_-=g$ for the resulting
functions. Thus a prime has nonzero value on a side exactly when it
is a vertex of this component on that side. Let $r$ be its least
prime on either side and choose $\sigma$ with $F_\sigma(r)\ne0$.
All nonzero prime values on a given side have the same sign.
Thus $F_\tau(n)\ne0$ exactly when some prime factor of $n$ occurs in
this component on side $\tau$. In particular factors below $r$ can be
discarded on either side. From
\eqref{rows} we have the useful rule
\begin{equation}\label{move}
 F_\tau(z)=-F_{-\tau}(jz+2\tau)
 \quad\text{if }K_\tau\le jz\le N_\tau,\quad F_\tau(j)=0.
\end{equation}
We show that $r$ leads to one of the three lists.

\smallskip
\noindent\emph{Exclusion of $r\le M/4$.}
By \eqref{small}, $r>B$. Neither $4r$ nor $5r$ can be in $I$, so
$4r\le K$. If $5r>M$, then $M/5<r\le K/4$ permits $j=6$ in
\eqref{move}. The other integer is $4t$ with $t=(3r+\sigma)/2$,
and
\[
 K+1\le9M/10-3/2<3t\le9K/8+3/2\le M .
\]
It follows that $F_{-\sigma}(4t)=0$, a contradiction.

Otherwise $5r\le K$. The inequalities $r>B\ge K/5-13/5$ and
$M\ge\lceil(6K-13)/5\rceil$ give $K+1\le6r\le M+2$.
Thus $g(r)=0$, and $f(r)=0$ if $5r=K$ or $6r\le M$.
The only remaining possibility has $K\ge5r+1$ and $N<12r$.
Since $5N\ge12K-21$, integrality forces $K=5r+1$ and $N=12r-1$.
If $r\equiv1\pmod3$, use $j=10$ to obtain
$f(r)=-g((5r+1)/6)=0$ by minimality. If $r\equiv-1\pmod3$, use
$j=8$ to obtain $f(r)=-g((4r+1)/3)=0$, since four times the last
argument is in $I$.

\smallskip
\noindent\emph{The range $M/4<r\le K/2$.}
Here $4r$ is admissible on either side. If $5r>N_\sigma$, then
$3r$ is admissible as well. The case $\sigma=+1$, $2r=K$ is
excluded by $f(K)=0$, leaving \eqref{paircond}. We obtain
\[
 F_\sigma(r)=-F_{-\sigma}(3r+2\sigma)=-F_{-\sigma}(2r+\sigma).
\]
The first argument on the right is prime to six and the second is
odd. If composite, their largest prime factors are at most
$(3r+2)/5$ and $(2r+1)/3$, respectively, both below $r$.
Hence all three vertices are prime, giving II.

Now let $5r\le N_\sigma$. If $r\equiv\sigma\pmod3$, the row with
$j=4$ in \eqref{move} reduces the opposite argument to
$(2r+\sigma)/3<r$. Otherwise $r\equiv-\sigma\pmod3$ and $j=5$
gives $F_\sigma(r)=-F_{-\sigma}(q)$ with $q=(5r+2\sigma)/3$.
We have $2q\le N_{-\sigma}$ since $r\le K/2$. If
$2q\ge K_{-\sigma}$, using \eqref{move} once more yields
\begin{equation}\label{reduce}
 F_\sigma(r)=F_\sigma(2q-2\sigma)
            =F_\sigma((5r-\sigma)/6)=0,
\end{equation}
as $2q-2\sigma=4(5r-\sigma)/6$ and the reduced argument is an
integer below $r$. For $\sigma=+1$, $2q=K+1$ also gives zero by
\eqref{small}. We are left with
$2q\le K-(1-\sigma)/2$, which gives $40r+10\sigma+6\le12K$.
Nonvanishing at $4r$ and \eqref{small} imply $4r>M+1-\sigma$,
hence $N\le8r+2\sigma-3$. Combining the bounds gives
\[
 40r+10\sigma+6\le12K\le5N+21\le40r+10\sigma+6 .
\]
Equality throughout gives $5N=12K-21$ and the two identities
in \eqref{exception}.

\smallskip
\noindent\emph{The boundary.}
Use the names in III without yet assuming primality. The first four
edges of \eqref{edges}, valid as integer identities, give
\[
 F_{-\sigma}(p)=F_{-\sigma}(q)=F_{-\sigma}(t)=F_{-\sigma}(d)
             =-F_\sigma(r)\ne0 .
\]
The odd number $p$ and the numbers $q,t<2r$ must be prime by
minimality. In particular $t$ is odd, so $r\equiv-\sigma\pmod4$.
Together with the congruence modulo three this gives the congruence
in \eqref{exception}. The last four edges now show that $a,u,w,v$
all have the same nonzero value as $r$ on side $\sigma$.
Since $w$ is prime to six, a composite $w$ would have all prime
factors at most $w/5<r$. Hence $w$ is prime.

Modulo five the residues $2,3,4$ for $\sigma r$ would make $p,t,w$,
respectively, divisible by five. Thus $r\equiv\sigma\pmod5$.
It follows that $a,d$ are coprime to $30$ and $7\nmid d$. If
composite they have largest prime factor at most $a/7$ and $d/11$,
respectively. Both bounds are below $r$.

Finally $u$ is odd and $v$ is coprime to $30$. If either is
composite it has a prime factor $y\ge r$ carrying nonzero value, so
$u=3y$ or $v=7y$, respectively. In both cases
\[
 \frac{15r-1}{14}\le y\le\frac{10r+1}{9}.
\]
By \eqref{exception} and $r\ge89$, both $4y,5y$ lie in
$[K_\sigma,N_\sigma]$, and
$K_{-\sigma}\le 2(5y+2\sigma)/3\le N_{-\sigma}$.
For $y\equiv\sigma\pmod3$ use $4y$ to reduce to $(2y+\sigma)/3$.
For $y\equiv-\sigma\pmod3$ use $5y$ and then \eqref{reduce} with
$y$ in place of $r$. Both resulting arguments are below $r$,
a contradiction. This proves III.

\smallskip
\noindent\emph{The range $r>K/2$.}
Put $m=\lfloor K/2\rfloor$. For $m<n<K$ each composite $n$ has all
prime factors at most $m$. For prime $n$ in this range, \eqref{even}
gives $f(n)=-g((n+1)/2)=0$. Thus $f$ vanishes up to $M$ by
\eqref{small}. For $m<z\le K+1$ we also have $g(z)=-f(z-1)$ from
\eqref{even}, except if $K$ is odd and $z=m+1$, when
$g(z)=g(K+1)=0$. Thus $g$ vanishes up to $M+2$.
Any remaining vertex occurs only once, as the prime itself.
The other endpoint must also be a surviving prime, giving I.
This exhausts the components.
\end{proof}

\section{Rank differences and sharpness}
In the range of Theorem~\ref{interval}, the rank loss
$R[2,N]-R[K,N]$ is exactly the number of components of types II and
III. Indeed, the type I components count precisely the conditions of
Theorem~\ref{prefix} for the pair, and the two ambient lattices agree.

\begin{corollary}\label{triples}
Let $s\ge151$ and $5N>24s-9$. Then
\begin{align*}
 R[2s-1,N]-R[2s,N]&=\ind_{N\le5s-3}\ind_{\{s,2s-1,3s-2\}\subseteq\pr},\\
 R[2s,N]-R[2s+1,N]&=\ind_{N\le5s-1}\ind_{\{s,2s+1,3s+2\}\subseteq\pr}.
\end{align*}
\end{corollary}
\begin{proof}
All three intervals satisfy $5N>12K-21$. Type I is independent
of $K$ and type III is excluded. In \eqref{paircond} increasing
$K$ from $2s-1$ to $2s$ can admit only $r=s,\sigma=-1$.
Increasing it once more can admit only $r=s,\sigma=+1$.
For these choices the second inequality becomes $N\le5s-3$
and $N\le5s-1$, respectively.
\end{proof}

In particular both indicators of the upper bound are one at $N=5s-3$.
For instance $s=173$ gives a drop for the positive sign at $N=862$.
The primes are $173,347,521$. The same component persists at $N=864$,
where the ranks for $K=346,347$ are $289,288$, and disappears at
$N=865$.

At $5N\ge12K-20$ only types I and II occur. Weakening the
inequality to $5N\ge12K-21$ admits type III, as shown by these
two examples.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$\sigma$& $r$ & $K$ & $N$\\
\midrule
$-1$ & $3\,631\,219\,909$  & $12\,104\,066\,363$ & $29\,049\,759\,267$\\
$+1$ & $13\,241\,613\,971$ & $44\,138\,713\,238$ & $105\,932\,911\,767$\\
\bottomrule
\end{tabular}
\end{center}
For each row, substitute $r,\sigma$ into III and test the nine
integers by trial division up to their square roots. The largest
required divisor bounds are $165027$ and $315138$, respectively.
Increasing $N$ by one adds $4p$ on the opposite side in the first
example and $8r$ on the indicated side in the second. In both cases
the balance for the nine vertices fails on the added row. These
finite examples establish sharpness of the additive constant. They
leave open the occurrence of such components at arbitrarily large
scales.

\newpage
\paragraph{Finite checks.}
The script \texttt{anc/check.py} constructs the initial matrices directly
from integer valuations. It uses rational elimination for the
maximal minors and reduces the uncompressed differences modulo
$2,3,1009$ for the example at $N=103$. A separate calculation
compares the ranks over $\mathbb F_2$ with the component counts on
$640$ intervals. For the two large examples it checks primality
and enumerates all multiples of the nine vertex labels in the
indicated intervals. This last check requires only the incident rows.

The script \texttt{anc/check\_prefix.py} verifies the fifteen
integral bases and four relation tails in Theorem~\ref{sharp}. It
checks the ranks of 281 prefix matrices modulo $2,3,5,1009$ and
multiplies out all four coordinates of the identity for $V^{24}$.
It also checks both rank differences of Corollary~\ref{triples}
at 72 choices of $(s,N)$. Both scripts and their outputs are in
\texttt{anc/}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on simultaneous products of shifted integers and their relation to prime constellations as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included deriving the classification of smaller prefixes and the explicit power example, and extending the interval for the triple counts. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}